\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\EG}{Erd\H{o}s--Gy\'arf\'as}
\newcommand{\TC}{Tutte--Coxeter}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\title{Squares in cubic bases and three restricted minima\\
for avoiding power-of-two cycles}
\author{wearewell124578}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A common construction for the \EG{} problem replaces the vertices of a
cubic graph by three-port gadgets. A square in the base can survive the
cycle-length test. We give a 14-vertex base with a square whose 78-vertex
expansion avoids cycles of lengths 4, 8 and 16. This is the smallest such
base in the four-gadget library of Garcia. With the 15-vertex gadget also
allowed, we prove a minimum of 78 over bases of arbitrary order when at
most one vertex is left unchanged. On the \TC{} graph the minimum is 370
when 32 is also forbidden, even with unrestricted singletons and triangles.
On a specified cyclic lift of order 620 the minimum is 8556 when 64 is
also forbidden and both gadget sizes and orientations respect the given
order-31 symmetry, using just the 7- and 15-vertex gadgets of Exoo.
The proofs combine a weighted ball count, a covering argument on cycles
and finite searches.
\end{abstract}

\section{Replacement and cycle lengths}

The \EG{} question asks whether every finite graph of minimum degree
at least three contains a cycle of power-of-two length
\cite{erdos}. Following Exoo \cite{exoo}, let $f(k)$ be the minimum order
of a nonempty simple cubic graph avoiding $C_{2^j}$ for $2\le j\le k$.
All our minima are within specified classes of constructions. In particular,
the lower bound in Theorem~\ref{thm:A} leaves the value of $f(4)$ open.
Each of the three examples below has a cycle of the next power-of-two
length, respectively 32, 64 and 128.

We work with a finite simple cubic base graph. Replace each vertex by a
connected gadget, attaching its incident edges bijectively to three ports.
For a singleton $B$ all three ports coincide. Otherwise the ports have
degree two in the gadget and all other vertices have degree three.
Let $T$ denote a triangle. We use $H=H_7$ and $F=H_{15}$ from
\cite{exoo}, together with the symmetric $H'=H'_7$ of \cite{garcia}.
For clarity, write $ij$ for the edge with endpoints $i$ and $j$.
Both $H$ and $H'$ have vertex set $\{0,\ldots,6\}$ and ports $0,1,2$.
Their edge sets are
\[
\begin{aligned}
 E(H)   &=\{13,34,42,51,26,35,50,06,64\},\\
 E(H')  &=\{03,04,13,15,23,26,45,46,56\}.
\end{aligned}
\]
To obtain $F$, take two copies $A,D$ of $H$ and a new vertex $z$,
add $1_A1_D,2_Az,2_Dz$, and use $z,0_D,0_A$ as ports in that order.

A cycle that meets more than one gadget uses exactly two external edges
of each visited gadget by parity at the three-edge cut. Contracting
gadgets thus gives a simple base cycle. Conversely, simple paths between
the appropriate ports may be chosen independently along a base cycle,
as in \cite{exoo,garcia}. Charge one external edge to each visit.
The table gives the contribution of a visit, including that edge.
The arm lengths are given in port order. A long turn at $H$ or $F$
uses the two longer arms.

\begin{center}
\begin{tabular}{@{}cccl@{}}
\toprule
Gadget & Order $s$ & Arm lengths & Attainable contributions\\
\midrule
$B$ & 1 & $(1/2,1/2,1/2)$ & $1$\\
$T$ & 3 & $(1,1,1)$       & $[2,3]$\\
$H$ & 7 & $(1,2,2)$       & $[3,7]$, or $[4,7]$ on a long turn\\
$H'$& 7 & $(3/2,3/2,3/2)$ & $[3,7]$\\
$F$ & 15& $(1,3,3)$       & $[4,15]$, or $[6,15]$ on a long turn\\
\bottomrule
\end{tabular}
\end{center}

Every integer in each interval occurs. This is checked by extending
a simple path from one port to the other over unused vertices of the
listed gadget. A separate enumeration of internal cycles gives no
forbidden lengths. Write $a(v,e)$ for the arm assigned to the incidence
$(v,e)$ and $w(xy)=a(x,xy)+a(y,xy)$. The attainable lengths above
a base cycle $C$ are exactly
\begin{equation}\label{eq:win}
 [m(C),M(C)]\cap\Z,\qquad
 m(C)=\sum_{e\in E(C)}w(e),\qquad M(C)=\sum_{v\in V(C)}s_v.
\end{equation}
Indeed, integer intervals add without gaps. Replacing $H'$ by $H$ in
any orientation can only shrink these intervals, preserving the order.
We may therefore omit $H'$ in exclusions and restore it when discussing
equality. For minimum orders we can work on connected bases, as each
component would itself give an admissible construction.

\section{A square that survives the test}\label{sec:square}

Proposition 6.1 of Garcia \cite{garcia} assumes a $C_4$-free base.
The first sentence of its proof also rules out every base containing
a square. We examine that stronger step in the original library
$\{B,T,H,H'\}$. Adding the four intervals shows that precisely two
multisets of visits to a square avoid $4,8,16$:
\[
 BBBT\ \longrightarrow\ [5,6],\qquad
 BTTH\ \longrightarrow\ [9,14]\quad\text{with a long turn at }H .
\]
For instance, the four lower endpoints can be chosen from $1,2,3,4$,
with corresponding upper endpoints $1,3,7,7$. Testing the sums of
these pairs gives the two possibilities above.

Here is a cubic base realizing the second possibility globally.
For each vertex $v$ the table gives its larger neighbours. Vertices 12
and 13 have none.
\begin{center}
\begin{tabular}{@{}cl@{\qquad}cl@{\qquad}cl@{}}
\toprule
$v$ & Neighbours & $v$ & Neighbours & $v$ & Neighbours\\
\midrule
0 & $1,2,3$ & 4 & $7$     & 8 & $10,12$\\
1 & $2,4$   & 5 & $8,9$   & 9 & $11,13$\\
2 & $5$     & 6 & $10,11$ &10 & $13$\\
3 & $4,6$   & 7 & $12,13$ &11 & $12$\\
\bottomrule
\end{tabular}
\end{center}
Use $T$ at $0,1$, use $B$ at $2,3$, and use $H$ at $4,\ldots,13$,
with the short arms pointing to
\[
 (7,2,10,4,12,5,8,9,7,9)
\]
in that order. The unique square is $(0,1,4,3)$, with interval
$[2+2+4+1,3+3+7+1]=[9,14]$. The order is $2\cdot3+2+10\cdot7=78$.
All 172 simple base cycles pass \eqref{eq:win}. As a second check,
direct enumeration in the expansion, counting each undirected cycle
once, gives
\begin{center}
\small
\begin{tabular}{@{}l*{14}{r}@{}}
\toprule
Length & 3&4&5&6&7&8&9&10&11&12&13&14&15&16\\
Count &22&0&11&22&11&0&1&6&15&20&15&6&1&0\\
\bottomrule
\end{tabular}
\end{center}
The example has a useful description by contraction. Combine the $T,T,B$
on $(0,1,2)$ to get an $H$. Its short port faces vertex 5.
The new triangle with $3,4$ uses long turns at both copies of $H$.
Combining it gives an $F$, leaving a Petersen base with nine $H$ and
one $F$. Thus the square reflects a choice of decomposition in a
construction related to Exoo's example. It does not contradict the
restricted statement of Proposition 6.1.

\subsection{Exhaustion of small bases}\label{sec:census}

The table counts connected simple cubic bases up to isomorphism.
A base is feasible if some marking from the original library, with any
number of $B$, gives order at most 78 and avoids $4,8,16$.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
Order & Bases & With a square & Feasible & Feasible with a square\\
\midrule
4 & 1 & 1 & 0 & 0\\
6 & 2 & 2 & 0 & 0\\
8 & 5 & 5 & 0 & 0\\
10 & 19 & 16 & 0 & 0\\
12 & 85 & 77 & 1 & 0\\
14 & 509 & 473 & 3 & 1\\
16 & 4060 & 3791 & 10 & 5\\
18 & 41301 & 38540 & 39 & 28\\
\bottomrule
\end{tabular}
\end{center}
Every feasible entry has minimum order 78. With $F$ added and
unrestricted $B$, a separate search through order 16 again gives no
smaller expansion. In the original library a safe square contributes
at most 14 vertices to the expansion. Hence any feasible base with
a square on at most 12 vertices has expansion order at most
$14+8\cdot7=70$, even without the budget assumption. The first five
rows therefore exclude all 101 such bases. The example on 14 vertices
is minimal in base order among examples with a square.

\paragraph{Base generation.}
Number vertices in breadth-first discovery order. When processing vertex
$i$, choose its still missing neighbours in increasing order, using
discovered vertices larger than $i$ of degree below three and consecutive
new vertices starting at the next unused label. Discard an empty queue
before all vertices are discovered. Every connected cubic graph has
such a numbering. Keep the lexicographically least sequence of forward
neighbour lists over all roots and orders of discovery of new neighbours.
A partial comparison can reject only after a strictly smaller determined
prefix is found. At completion the sequence determines the graph, hence
there is one representative per isomorphism class.

\paragraph{Gadgets and orientations.}
With $n$ base vertices the budget is $(78-n)/2$ units. Assign costs
$0,1,3,7$ to $B,T,H,F$, respectively. For pruning, complete a partially
marked cycle in isolation at minimum cost, allowing a long turn at each
$H,F$. This lower bound on the remaining cost is obtained recursively
by minimizing over the next unmarked position. Reject if it exceeds the
remaining budget. It is enough to use this optional test on cycles of
length at most ten with at most three unmarked positions.

For each complete size assignment inspect \emph{all} base cycles of
length at most 16. Longer ones have $m(C)>16$. For a cycle of length
$\ell$ let $a,c,d$ be the numbers of $T,H,F$ and let $p$ be the
largest member of $\{4,8,16\}$ at most $M(C)$, or zero if none exists.
By \eqref{eq:win} the exact constraint is
\[
 \#H_{\rm long}+2\#F_{\rm long}\ \ge\ 1+p-\ell-a-2c-3d.
\]
Branch over all three short-arm choices at an undecided vertex of an
unsatisfied constraint. A branch fails if even all remaining long turns
would be insufficient. Once every constraint is met, arbitrary choices
at the remaining vertices suffice. This proves the validity of the
search tests, including when at most one $B$ is allowed below.

\section{The bound for an arbitrary base}

\begin{theorem}\label{thm:A}
Use $B,T,H,H',F$ on any nonempty finite simple cubic base, with at most
one $B$. If the expansion avoids $4,8,16$, its order is at least 78.
At equality, after combining a triangle containing $B$ if necessary,
the base is the Petersen graph with nine $H$ and one $F$.
This classifies the base and the types of gadgets, without asserting
uniqueness of the wiring.
\end{theorem}

\subsection{The volume of the unfolded ball}

We first replace each $H'$ by an $H$. Let $b,t,h,f$ be the multiplicities
of $B,T,H,F$, with $n=b+t+h+f$ and expansion order $V=b+3t+7h+15f$.
Regard each base edge as a segment of length $w(e)$. The total length and
the mean edge length are
\[
 L=\tfrac32 b+3t+5h+7f,\qquad \overline w=\frac{2L}{3n}.
\]
Suppose $V\le78$. At each vertex $v$ unfold all nonbacktracking walks
to radius $R=17/2$, keeping different walks separate even when their
images coincide. Denote the resulting tree by $\mathcal T_v$ and use
length as volume. There are three initial rays and one extra ray at
every subsequent branching. Thus
\begin{equation}\label{eq:volume}
 \vol(\mathcal T_v)=3R+
 \sum_{j\ge1}\ \sum_{\substack{P\text{ from }v\\ |E(P)|=j}}
 (R-w(P))_+ ,
\end{equation}
where the inner sum counts nonbacktracking walks, including multiplicity
of edges in $w(P)$, and $x_+=\max(x,0)$. Across all roots there are
$3n\,2^{j-1}$ oriented walks of $j$ steps. At each step every directed
edge occurs equally often, so the mean length is $j\overline w$.
When $b=0$ the lengths are integral and
$(R-x)_+\ge(9-x)/2$ for integral $x$. Using these linear lower bounds,
nonnegativity, and just the first four steps, put
\begin{equation}\label{eq:delta}
\begin{aligned}
 D_j&=\max\{0,3nR-2jL\},\\
 D_j^*&=\begin{cases}
  \max\{D_j,(27n-2jL)/2\},& b=0,\\
  D_j,& b=1,
 \end{cases}\\
 \Delta&=3nR-nL+\sum_{j=1}^4 2^{j-1}D_j^* .
\end{aligned}
\end{equation}
The image of each tree has length at most $L$. Consequently
$\Delta\le U$ for any upper bound $U$ on total repeated length in
the projections, summed over the roots separately.

\subsection{Which cycles can cause an overlap?}

Call a base cycle short if $m(C)\le16$. Then $M(C)\le15$ by
\eqref{eq:win}. Listing the multiplicities with at most one $B$,
order sum at most 15, and an interval missing 4 and 8 gives the
following complete list.
\begin{center}
\begin{tabular}{@{}ccl@{}}
\toprule
Edges & Types & Weighted circumference\\
\midrule
3 & $BTT$ or $BHH$ & 5 or 9, respectively, both $H$ turns long\\
4 & $BTTH$ & 9, with a long turn at $H$\\
5 & $TTTTT$ or $BTTTT$ & 10 or 9, respectively\\
\bottomrule
\end{tabular}
\end{center}

A triangle through $B$ has $m\le1+6+6<17$, so it is of the first
type. Combining a $BTT$ gives $H$ and combining a $BHH$ with its two
long turns gives $F$, by the edge descriptions. In each case the
three external neighbours are distinct. Otherwise a second triangle
shares an edge. If it also contains $B$, the outer square is $BTTT$
or $BHHH$, both impossible by \eqref{eq:win}. If it omits $B$, the
shared vertices have types $TT$ or $HH$. Its minimum length is at
most $4+4+6=14$ and its maximum is at least 9. If the maximum is less
than 16, the only possibility is $TTT$ or $TTH$, for which the interval
contains 8. Otherwise it contains 16. Thus contraction gives a simple
cubic base with $b=0$ and the same expansion.

Assume henceforth that no triangle contains $B$. The short cycles are
vertex-disjoint. To prove this, two intersecting cycles in a cubic graph
must share an edge. Their symmetric difference is a nonempty union of
vertex-disjoint cycles with at most eight edges in total. Its vertices
have types in $\{B,T,H\}$. A triangle on these types would be short,
and a square would require the unique $B$. Hence the difference cannot
contain two components. There are three cases for the single cycle.

\begin{itemize}
\item Two pentagons give an even cycle of length at most eight with
only $T$ and possibly one $B$. It is short and absent from the list.
\item A square and a pentagon give an odd cycle of length at most
seven with at most one $H$, so $m\le 6\cdot2+4=16$. The $H$ on the
square survives because it is absent from the pentagon. There is no
such short odd cycle.
\item Two squares give an even cycle of length at most six with at
most two $H$, so $m\le4\cdot2+2\cdot4=16$. Distinct $H$ vertices
both survive. A shared $H$ cancels because there is only one long turn
at that vertex. Neither case leaves exactly one $H$ as required.
\end{itemize}

\subsection{Counting the repeated length}\label{sec:loss}

Every base cycle now has weighted length at least $9>R$. Thus the
projected path from a root to an interior point of a tree edge is
simple. If two distinct paths reach the same point, their union has
length less than 17, ignoring the radius boundary of measure zero.
Every cycle in this union is short, since cycle lengths are integral.
There can be only one, by disjointness and the lower bound 9.
The paths therefore have a common prefix to a vertex $i$ on that cycle,
run along opposite arcs, and either end on the cycle or continue along
a common tail. We charge every pair, since $k-1\le\binom{k}{2}$ at a
point covered $k$ times.

Fix a cycle of weight $W$, a prefix of length $x$ and the entry $i$.
Write $d(i,j)$ for shorter arc length. The overlap on the cycle is
$(2R-2x-W)_+$. A tail leaving at $j$ has at most
$r=R-x-W+d(i,j)$ length available after the longer arc. If $e_j,f_j$
are lower bounds on the first two off-cycle edge lengths, a bound on
the total tail length is
\[
 A_j(r)=r_++(r-e_j)_++2(r-e_j-f_j)_+ .
\]
Indeed, the third edge cannot be completed. For $W=10$ the available
length is at most $3.5$ and each edge has length at least $1.5$.
For $W=9$ it is at most 4 and $B$ is already on the cycle, so the first
three off-cycle lengths sum to at least $1.5+2+2$.
The same bounds apply to the prefix read backwards, since
$x<R-W/2\le4$. For a fixed entry there is one root on the cycle,
at most one root one edge away on the external branch and at most
two roots two edges away. Set
\[
 P_i(x)=(2R-2x-W)_++\sum_j A_j\bigl(R-x-W+d(i,j)\bigr).
\]
By monotonicity a bound for all contributions from this cycle is
\begin{equation}\label{eq:loss}
 \sum_i\bigl(P_i(0)+P_i(e_i)+2P_i(e_i+f_i)\bigr).
\end{equation}

In the last three rows of the table the cyclic edge list starts at $B$,
with $(e_i,f_i)=(1.5,2)$ there and $(2,2)$ elsewhere.
\begin{center}
\begin{tabular}{@{}llr@{}}
\toprule
Cyclic edge lengths & External bounds & \eqref{eq:loss}\\
\midrule
$2,2,2,2,2$ & $(2,2)$ throughout if $b=0$ & 90\\
$2,2,2,2,2$ & $(1.5,1.5)$ throughout if $b=1$ &115\\
$1.5,2,2,2,1.5$ & $B$ on the cycle &131\\
$2.5,3,2,1.5$ & $B$ on the cycle &92\\
$1.5,3,3,1.5$ & $B$ on the cycle &96\\
\bottomrule
\end{tabular}
\end{center}
For example, in the first row a root at $i$ gives at most
$7+2(2.5+0.5)+2(0.5)=14$. Its external neighbour contributes at most
4, giving $5(14+4)=90$.

\subsection{No singletons}

If $b=0$, take $U=90\floor{t/5}$. Substitution into \eqref{eq:delta}
leaves exactly three rows satisfying $\Delta\le U$ for even $n\ge4$
and $V\le78$. It suffices to loop over the integers
$0\le t\le26$, $0\le h\le11$, $0\le f\le5$.
\begin{center}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$n$ & $t$ & $h$ & $f$ & $V$ & $\Delta$ & $U$\\
\midrule
10 & 0 & 9 & 1 & 78 & $-20$ &0\\
12 & 2 & 10 & 0 & 76 & $-8$ &0\\
14 & 5 & 9 & 0 & 78 & 24 &90\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Twelve vertices.}
With only $T,H$, girth is at least five by \eqref{eq:win}. At any
vertex $v$ the first two layers contain $3+6$ vertices, leaving just
two outside the ball. Of the 12 free half-edges of the second layer,
at most six can go outside, leaving at least three edges within the
layer. Each such edge yields a pentagon through $v$. Hence the total
number $p$ of pentagons satisfies $5p\ge36$ and $p\ge8$.

A pentagon containing $a$ triangles as gadgets has minimum length
$15-a+\#H_{\rm long}$, and its maximum is above 16 since $a\le2$.
It needs at least $2+a$ long turns. Each $H$ can supply a long turn
to at most two pentagons. Indeed, for its fixed pair of long-arm
neighbours, the two sets of two next vertices are joined by a matching,
as any repeated endpoint would give a square. The ten copies of $H$
therefore supply at most 20 turns, while the demand is at least
$2p+2\cdot3\ge22$.

\paragraph{Fourteen vertices.}
Since $\Delta>0$, the five $T$ must form a pentagon. Their external
neighbours are five distinct pairwise nonadjacent $H$ vertices.
A chord, a repeated neighbour or an edge between two such neighbours
would give, along the shorter arc, a triangle, a square or a mixed
pentagon containing at least two $T$. In the latter case the minimum
is at most $2+2+4+4+4=16$ and the maximum is above 16.
For the same reason external neighbours of consecutive $T$ cannot
have a further common neighbour. The five external neighbours must
send ten edges to four vertices. Each can receive at most two, since
an independent set on a pentagon has at most two vertices.

\paragraph{Ten vertices.}
There is one $F$. Triangles are impossible and every square contains
$F$. For each pair of neighbours of $F$, there is at most one other
common neighbour, since two would give a square avoiding $F$.
Thus all squares together use at most $1+3+3=7$ vertices.
Choose a root on no square. Its first two layers exhaust the other
nine vertices. The six vertices of the second layer induce a 2-regular
triangle-free graph, hence a hexagon. Siblings on it are nonadjacent.
If two siblings are at distance two, label them $0,2$ cyclically.
Then 4 must be paired with 1 and the remaining pair is $3,5$.
The two squares using arcs $0,1,2$ and $3,4,5$ are disjoint, a
contradiction. All sibling pairs are therefore opposite, which gives
the Petersen graph.

Use outer cycle $(0,1,2,3,4)$, spokes $i(i+5)$, $0\le i<5$, and
inner cycle $(5,7,9,6,8)$. Put $F$ at 0 and $H$ elsewhere. One
choice of short-arm neighbours in vertex order is
\[
 (1,0,1,4,9,8,1,5,3,7).
\]
With $F$ fixed at 0 by vertex transitivity, testing the twelve pentagons
over $3^{10}$ orientations gives 48 passing choices. Every cycle of
length at least six has minimum at least 18. In none of the 48 choices
can any $H$ be replaced by $H'$ while preserving admissibility.
These counts are for labelled orientations. Since $H'$ could be replaced
by $H$ in any orientation, and long turns were essential at both $H$ vertices of each $BHH$
contraction, this also settles equality in the enlarged library with $H'$.

\subsection{One singleton}

Suppose $b=1$ and $B$ lies on no triangle. At most one short cycle
contains $B$. By \eqref{eq:loss} take $U$ to be the maximum of the
applicable entries
\[
\begin{array}{ll}
 115\floor{t/5} & \text{always},\\
 131+115\floor{(t-4)/5} & t\ge4,\\
 96+115\floor{(t-2)/5} & t\ge2,\ h\ge1.
\end{array}
\]
For even $n\ge18$ and $V\le78$, the same integer loop in
\eqref{eq:delta} gives $\Delta-U\ge20$, with minimum at
$(n,t,h,f)=(20,14,5,0)$ where $\Delta=381$ and $U=361$.

For $n\le16$ the search of Section~\ref{sec:census} with $F$ allowed
and $b\le1$ finds one feasible base of each of orders 10 and 12,
and no others. The numbers of feasible assignments of sizes on these
representatives are 10 and 30, respectively. Every such assignment
has order 78, and whenever $b=1$ the singleton lies on a triangle.
The contraction above now reduces the remaining case to $b=0$.
This proves Theorem~\ref{thm:A}.\hfill$\square$

\paragraph{A consequence for further searches.}
Any smaller admissible expansion in the enlarged library would require
at least two singletons. Splitting each $F$ into a triangle of types
$B,H,H$ preserves the expansion and gives a simple cubic base for the
original library. By Section~\ref{sec:census} we must also have
$n+2f\ge20$.

\section{The \TC{} base}

\begin{theorem}\label{thm:B}
On the \TC{} graph $Q$, with arbitrary use of $B,T,H,H',F$, the
minimum order avoiding $4,8,16,32$ is 370.
\end{theorem}

Henry \cite{henry} obtained a 370-vertex construction.
Marsza{\l}ek \cite{mars} proved that in the cubic case of his family,
using $H,F$, forbidding 32 alone forces at least 370 vertices.
Albayrak \cite{alp} also reports this optimality. Here singletons and
triangles can occur arbitrarily often. This introduces the possibility
of an eight-cycle with upper endpoint below 32, which we address first.

Use the labelling of \cite{garcia}, with the edges of a 30-cycle in
order on $\Z/30\Z$, together with the following chords for $0\le i<5$
and indices reduced modulo 30:
\[
 (29+6i,12+6i),\qquad(28+6i,7+6i),\qquad(26+6i,3+6i).
\]

\subsection{An explicit marking}

Use $H$ at $7,8,12,13,16,17,22,23,25,26$ and $F$ elsewhere.
The short arms point to the following neighbours in vertex order,
reading across successive rows:
\[
\begin{array}{rrrrrrrrrr}
1&2&9&4&5&18&5&6&15&10\\
19&10&29&4&21&14&15&0&19&20\\
27&20&1&6&11&24&3&28&29&0
\end{array}
\]
The edge weights are 4 on 36 edges, 5 on eight edges and 6 on one.
The girth is eight. Among the 90 eight-cycles the frequencies of
$m(C)=33,34,35,36,37$ are $43,30,12,4,1$, respectively.
Longer cycles have minimum at least 36. The marking gives order
$10\cdot7+20\cdot15=370$. A shortest-path check after deleting each
external edge in turn gives shortest cycle length through that edge
33 in 44 cases and 34 in one case.

\subsection{Every eight-cycle has minimum at least 33}

Call a cycle light if $M(C)<32$ and heavy otherwise. Then every heavy
cycle has $m(C)\ge33$. Replace $H'$ by $H$ as before.
Let $r_v$ be the largest possible lower endpoint for a visit to $v$,
respectively $1,2,4,6$ on $B,T,H,F$. In particular $r_v\le(s_v+1)/2$.

We record small incidence counts for the given edge list. Group the
simple four-edge paths by their unordered pairs of endpoints, reversing
each path as needed to start at its smaller endpoint. There are 120
pairs, each at distance four, with three internally disjoint paths per
pair. Their union is denoted by $\Theta$. Taking two of the paths
at a time gives three eight-cycles. Joining eight-cycles that occur in
a common $\Theta$ yields a connected graph on the 90 eight-cycles.
Each edge of $Q$ occurs in 32 of the $\Theta$ and each vertex occurs
as an endpoint eight times. These counts and connectivity follow by
the indicated enumeration on 30 vertices.

\paragraph{A single $\Theta$ cannot mix light and heavy cycles.}
Let $I,J,K$ be the sets of internal vertices of the paths between
$x,y$ and put $S=I\cup\{x,y\}$. Suppose $S\cup J$ is light and
$S\cup K$ heavy, identifying a cycle with its vertex set here.
The order sum on a light eight-cycle is even and at most 30.
Then $\sum_S s_v\le27$ and $\sum_S r_v\le16$. Heaviness forces
$\sum_K r_v\ge17$, hence all three vertices of $K$ are $F$ and
$\sum_S r_v\ge15$. On $S\cup J$ the sum of $r_v$ is at most 19,
so $\sum_J r_v\le4$. As $s_x+s_y\le24$, the endpoints cannot both
be $F$, and $r_x+r_y\le10$. The third cycle is heavy because it has
three $F$, but its minimum is at most $4+18+10=32$, a contradiction.

\paragraph{The eight-cycles cannot all be light.}
Set $a_v=(s_v-1)/2$. On a light even cycle of length $\ell$,
$\sum_C a_v\le(30-\ell)/2$. If the vertices of a cycle $D$ of
length $\ell+2$ are covered by two such cycles, then
\[
 m(D)\le\ell+2+\sum_{v\in D}a_v\le\ell+2+30-\ell=32.
\]
Thus $D$ must be light as well. The following list provides a sequence
of covers. Write $i\ldots j$ for all successive integers from $i$ to $j$.
Each row after the first is covered by the preceding row together with
its translate by the indicated offset. Addition of 6 is an automorphism
of $Q$, so the implication holds simultaneously for all translates by
multiples of 6, without imposing any symmetry on the marking.
\begin{center}
\small
\begin{tabular}{@{}rll@{}}
\toprule
Length & Cyclic vertex order & Offset\\
\midrule
8 &$0\ldots3,26\ldots29$ & ---\\
10 &$0\ldots7,28,29$ & 6\\
12 &$0\ldots5,18,19,10,11,12,29$ & 12\\
14 &$0\ldots10,19,18,17$ & 6\\
16 &$0\ldots11,24,25,16,17$ & 6\\
18 &$0\ldots17$ & 6\\
20 &$0\ldots14,21,20,27,28,29$ & 12\\
22 &$0\ldots16,25\ldots29$ & 12\\
24 &$0\ldots20,27,28,29$ & 6\\
26 &$0,1,22,23,24,25,16,15,14,21,20,19,10,11,$ & 6\\
   & $\quad 12,13,4,3,2,9,8,7,6,5,18,17$ & \\
28 &$0,17,16,25,24,23,6\ldots14,21,22,1\ldots5,18,19,20,27,28,29$ & 6\\
30 &$0\ldots29$ & 6\\
\bottomrule
\end{tabular}
\end{center}
If all eight-cycles were light, the Hamiltonian cycle would be light,
forcing all gadgets to be $B$ since any larger gadget adds at least two.
Then the expansion contains an eight-cycle. By connectivity and the
preceding argument all eight-cycles are heavy.

\subsection{An integer certificate}

Write $p,q,r$ for the weighted lengths of the three paths of a $\Theta$.
Their pairwise sums are at least 33. The paths have integral lengths
unless exactly one endpoint is $B$, since all internal visits contribute
integers. Thus $p+q+r\ge50$ except possibly in the mixed endpoint
case, where it is at least $49.5$. There are at most $8b$ exceptions.
Counting edge occurrences and using $b+t+h+f=30$ gives
\begin{equation}\label{eq:tc}
 32L\ge120\cdot50-4b,\qquad V=4L-390+8b+4t .
\end{equation}
For $b\ge2$, $V\ge360+7.5b+4t\ge375$. For $b=1$ and $t\ge1$ this
already exceeds 370. If $b=1,t=0$, then $V=204+8f\ge367.5$, hence
$V\ge372$.

It remains to treat $b=0$. Then $L$ is an even integer. If every
edge has weight at most 4 then $L\le180$, contradicting \eqref{eq:tc}.
Choose an edge $e$ of weight at least 5. For each edge $d$, including
$e$, count the eight-cycles containing both $e$ and $d$. The five
classes corresponding to counts $16,8,4,2,1$ have sizes $1,4,8,16,16$.
Let $\sigma_e(\Theta)$ be the vector counting the edges of $\Theta$
in these classes in this order. Give $\Theta$ the coefficient $\lambda$
below, and give all unlisted vectors coefficient zero.
\begin{center}
\begin{tabular}{@{}cr@{}}
\toprule
$\sigma_e(\Theta)$ & $\lambda$\\
\midrule
$(0,2,3,3,4)$ & 3\\
$(0,0,2,6,4)$ & 3\\
$(0,0,0,6,6)$ & 1\\
\bottomrule
\end{tabular}
\end{center}
For each of the 45 choices of $e$, summing over the 120 path triples
gives $\sum_\Theta\lambda=88$, and
$\sum_{\Theta\ni d}\lambda=24$ for every $d\ne e$, with zero for $e$.
This finite identity involves only the base. Applying it to the
inequalities for the path triples gives
\[
 24\bigl(L-w(e)\bigr)\ge88\cdot50=4400.
\]
Integrality gives $L-w(e)\ge184$, so $L\ge189$, and parity gives
$L\ge190$. Hence $V\ge370+4t$ by \eqref{eq:tc}, completing the
proof of Theorem~\ref{thm:B}.\hfill$\square$

\section{A cyclic lift on 620 vertices}

\begin{theorem}\label{thm:C}
On the base specified below, use $H,F$ only. Require both the types and
the short arms to be equivariant under $(v,j)\mapsto(v,j+1)$. The minimum
order avoiding $4,8,16,32,64$ is 8556.
\end{theorem}

The base was obtained from the sextet graph construction
\cite{biggs}. All checks here use the following explicit description,
so no identification of isomorphism types is needed. Use the vertices
$(v,j)$ for $0\le v<20$ and $j\in\Z/31\Z$. A triple $(x,y,d)$ gives
edges from $(x,j)$ to $(y,j+d)$ for all $j$. Take the 17 triples
\[
 \bigl(\max(0,\floor{(y-2)/2}),y,0\bigr),\qquad 1\le y\le17,
\]
and the following thirteen:
\[
\begin{array}{rrrr}
(8,16,12)&(8,11,18)&(9,17,10)&(9,10,15)\\
(10,14,22)&(11,18,0)&(12,14,29)&(12,18,27)\\
(13,15,3)&(13,16,11)&(15,19,0)&(17,19,14)\\
(18,19,1)&&&
\end{array}
\]

\subsection{Construction}

The base has girth 15. Put $H$ on orbits $4,14,16$ and $F$ elsewhere.
The first coordinates of the short-arm neighbours, in order of $v$,
are
\[
 (1,5,0,9,11,12,2,17,3,17,\ 9,8,18,15,12,6,13,19,11,15).
\]
Each determines a unique neighbour. The order is $93\cdot7+527\cdot15
=8556$. Every edge has weight at least 4, so it suffices to check
base cycles of lengths 15 and 16. The 1984 cycles of length 15 have
least minimum 65, and the 4185 cycles of length 16 have least minimum
67. In the expansion the shortest cycle through each of the 930
external edges has length 65.

\subsection{Excluding a fourth small orbit}

If four or more orbits use $H$, change all but four of these orbits to
$F$ keeping the short arms fixed. Minimum lengths do not decrease and
each base cycle already has maximum above 64, since $15\cdot7>64$.
It suffices to exclude exactly four $H$ orbits, for which we use
only the 15-cycles.

At each occurrence of $(v,j)$ on a 15-cycle, record the incident edge
missed by the cycle. Number the three neighbours in increasing order of
first coordinate by $0,1,2$. If the missed neighbour has index $k$,
record $3v+k$. Sort the 15 entries, retaining repetitions. This gives
64 distinct rows, each occurring 31 times. Let $a_{i,v,k}$ be the
multiplicity of $3v+k$ in row $i$. For short-arm index $k_v$, exactly
$a_{i,v,k_v}$ visits to orbit $v$ in that row are long turns.

Let $S$ be the four small orbits and set $p_i=\sum_{v\in S,k}a_{i,v,k}$.
The minimum starts at $60-p_i$, gaining one for a long turn at $H$
and two at $F$. After fixing the orientations on $S$ it must satisfy
\begin{equation}\label{eq:periodic}
 \sum_{v\notin S}a_{i,v,k_v}\ \ge\
 \ceil{\frac{5+p_i-\sum_{v\in S}a_{i,v,k_v}}{2}},
 \qquad 1\le i\le64 .
\end{equation}

Enumerate the permutations of the 20 first coordinates preserving
adjacency in the quotient. A permutation acts on each neighbour index
by mapping the corresponding neighbour and taking its index at the new
vertex. Keep it if this induced action preserves the 64 rows as a set.
There are 15 such permutations. It is enough that they preserve
\eqref{eq:periodic}, regardless of whether they lift to base
automorphisms. The $\binom{20}{4}=4845$ choices for $S$ reduce to
327 lexicographically least representatives. With $3^4=81$ orientations
for each we have 26,487 subproblems.

For each subproblem put $m_{iv}=\max_k a_{i,v,k}$. Start with the
slack in row $i$ given by the sum of $m_{iv}$ over the 16 unassigned
variables minus the right side of \eqref{eq:periodic}. Branch on all
three choices for $v$ and subtract $m_{iv}-a_{i,v,k_v}$ in each row.
Discard any prefix with negative slack in any row. This is sound since
slack can only decrease, and at full depth it checks the exact inequalities.

To reproduce the intermediate counts, fill the branching order from
last position to first. Initially $c_i=0$. At each step choose the
unused $v\notin S$ maximizing $\sum_i(2c_i-9)m_{iv}$, breaking ties
by least index, then add $m_{iv}$ to each $c_i$. With just the row
test, the numbers of surviving prefixes at depths 13 through 16 are
\[
 3{,}033{,}074,\quad 98{,}684,\quad 348,\quad 0 .
\]
The supplementary implementation stores the 64 slacks as base-32
digits, using their high bits to detect negative differences. The
initial nonnegative slacks are below 16 and each decrement is at most
two. Thus the least significant digit to underflow sets its high bit,
while a subtraction without underflow sets none.

A second run of the original search used the additional necessary
condition that the sum of the positive residual demands is at most
16 times the number of unassigned variables. This follows from
$\sum_i a_{i,v,k}=16$ for every $v,k$. It left 131 prefixes at depth
15 and again none at depth 16. The row test alone suffices for the
lower bound. This proves Theorem~\ref{thm:C}.\hfill$\square$

\paragraph{Scope.}
Albayrak \cite{alp} reports a marking of order 8596 on the Biggs--Hoare
graph $S(31)$ and one of order 8514 on a different base of order 702.
Brooks \cite{brooks} reports order 8490 on the latter base of
Pol\'a\v{c}ek. These comparisons use the authors' descriptions.
The value 8556 concerns a particular symmetry constraint. It gives
no improvement on the reported unrestricted upper bound.

\section*{Reproducibility}

The supplementary directory \texttt{anc/} contains Python scripts and
tab-separated data. Use Python 3.10 or later with assertions enabled,
running the commands from that directory. Only the standard library is
needed. The original searches for the small bases and the periodic
exclusion used C\# implementations. The accompanying Python versions
implement the tests described above.
\begin{itemize}
\item \texttt{python -B verify.py} reconstructs all three expansions
and compares the edges to the supplied lists. The three columns are the
two zero-based endpoints and a flag equal to 1 for an external edge.
The script enumerates internal cycles and, for each external edge,
deletes it and computes the distance between its endpoints. For the
78-vertex graph it also counts every cycle through length 16.
The three additional cycle lists exhibit the next power-of-two lengths.
\item \texttt{python -B lemmas.py} checks the volume tables, the
Petersen orientations, the incidence counts, the covering sequence,
all 45 coefficient identities and the orbit reduction. It reconstructs
the rows and representatives used by \texttt{python -B periodic.py},
which runs the full row test for Theorem~\ref{thm:C}.
\item \texttt{python -B census.py} checks the square minimum and the
finite part of Theorem~\ref{thm:A} using \texttt{bases.tsv}. Each row
contains the order and the edge list in consecutive pairs of letters,
starting with A for vertex zero. Use \texttt{--extended} for both
larger searches, \texttt{--regenerate} to compare the supplied graphs
with a fresh breadth-first generation, or \texttt{--order 12} to
restrict the run to one order. The larger computations take considerably
longer than the direct witness checks.
\item \texttt{python -B negative.py} changes one gadget or one
orientation in each example and exhibits a resulting forbidden cycle.
\end{itemize}

\section*{Contribution and use of AI}

The human contributor selected the problem, directed the investigation
and checked and understood the square counterexample in
Section~\ref{sec:square}. OpenAI's Codex developed the arguments,
wrote and ran the verification programs and drafted the manuscript.
The remaining proofs and computations have not been checked and
understood by a human contributor. No formal verification of the present
proofs is claimed.

\end{document}